\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{lmodern}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem{remark}{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\Pp}{\mathcal P}
\newcommand{\Oo}{\mathcal O}
\newcommand{\X}{\mathcal X}
\newcommand{\Y}{\mathcal Y}
\newcommand{\Lcal}{\mathscr L}
\usepackage{mathrsfs}
\title{Sign-sensitive resonant response to prescribed toroidal pairs in pipe Poiseuille flow}
\author{Yin Haining\\\small ORCID: \href{https://orcid.org/0009-0002-0767-5417}{0009-0002-0767-5417}}
\date{4 January 2027 (preprint)}
\input{glyphtounicode}
\pdfglyphtounicode{A}{0041}
\pdfglyphtounicode{B}{0042}
\pdfglyphtounicode{C}{0043}
\pdfglyphtounicode{D}{0044}
\pdfglyphtounicode{Delta}{2206}
\pdfglyphtounicode{E}{0045}
\pdfglyphtounicode{F}{0046}
\pdfglyphtounicode{G}{0047}
\pdfglyphtounicode{H}{0048}
\pdfglyphtounicode{I}{0049}
\pdfglyphtounicode{J}{004A}
\pdfglyphtounicode{K}{004B}
\pdfglyphtounicode{L}{004C}
\pdfglyphtounicode{M}{004D}
\pdfglyphtounicode{N}{004E}
\pdfglyphtounicode{O}{004F}
\pdfglyphtounicode{Omega}{2126}
\pdfglyphtounicode{P}{0050}
\pdfglyphtounicode{Phi}{03A6}
\pdfglyphtounicode{Psi}{03A8}
\pdfglyphtounicode{Q}{0051}
\pdfglyphtounicode{R}{0052}
\pdfglyphtounicode{S}{0053}
\pdfglyphtounicode{T}{0054}
\pdfglyphtounicode{U}{0055}
\pdfglyphtounicode{V}{0056}
\pdfglyphtounicode{W}{0057}
\pdfglyphtounicode{X}{0058}
\pdfglyphtounicode{Y}{0059}
\pdfglyphtounicode{Z}{005A}
\pdfglyphtounicode{a}{0061}
\pdfglyphtounicode{angbracketleft}{27E8}
\pdfglyphtounicode{angbracketright}{27E9}
\pdfglyphtounicode{arrowdblleft}{21D0}
\pdfglyphtounicode{arrowdblright}{21D2}
\pdfglyphtounicode{arrowright}{2192}
\pdfglyphtounicode{asteriskmath}{2217}
\pdfglyphtounicode{b}{0062}
\pdfglyphtounicode{bar}{007C}
\pdfglyphtounicode{bardbl}{2225}
\pdfglyphtounicode{braceleft}{007B}
\pdfglyphtounicode{braceleftbig}{007B FE01}
\pdfglyphtounicode{braceright}{007D}
\pdfglyphtounicode{bracerightbig}{007D FE01}
\pdfglyphtounicode{bracketleft}{005B}
\pdfglyphtounicode{bracketright}{005D}
\pdfglyphtounicode{c}{0063}
\pdfglyphtounicode{chi}{03C7}
\pdfglyphtounicode{colon}{003A}
\pdfglyphtounicode{comma}{002C}
\pdfglyphtounicode{d}{0064}
\pdfglyphtounicode{delta}{03B4}
\pdfglyphtounicode{e}{0065}
\pdfglyphtounicode{eight}{0038}
\pdfglyphtounicode{element}{2208}
\pdfglyphtounicode{emdash}{2014}
\pdfglyphtounicode{endash}{2013}
\pdfglyphtounicode{equal}{003D}
\pdfglyphtounicode{equivalence}{2261}
\pdfglyphtounicode{equivasymptotic}{224D}
\pdfglyphtounicode{eta}{03B7}
\pdfglyphtounicode{f}{0066}
\pdfglyphtounicode{ff}{0066 0066}
\pdfglyphtounicode{ffi}{0066 0066 0069}
\pdfglyphtounicode{fi}{0066 0069}
\pdfglyphtounicode{five}{0035}
\pdfglyphtounicode{fl}{0066 006C}
\pdfglyphtounicode{four}{0034}
\pdfglyphtounicode{g}{0067}
\pdfglyphtounicode{greater}{003E}
\pdfglyphtounicode{greaterequal}{2265}
\pdfglyphtounicode{h}{0068}
\pdfglyphtounicode{hatwider}{02C6 FE02}
\pdfglyphtounicode{hyphen}{002D}
\pdfglyphtounicode{i}{0069}
\pdfglyphtounicode{infinity}{221E}
\pdfglyphtounicode{integraldisplay}{222B FE02}
\pdfglyphtounicode{integraltext}{222B FE01}
\pdfglyphtounicode{j}{006A}
\pdfglyphtounicode{k}{006B}
\pdfglyphtounicode{kappa}{03BA}
\pdfglyphtounicode{l}{006C}
\pdfglyphtounicode{lambda}{03BB}
\pdfglyphtounicode{less}{003C}
\pdfglyphtounicode{lessequal}{2264}
\pdfglyphtounicode{lscript}{2113}
\pdfglyphtounicode{m}{006D}
\pdfglyphtounicode{minus}{2212}
\pdfglyphtounicode{mu}{00B5}
\pdfglyphtounicode{multiply}{00D7}
\pdfglyphtounicode{n}{006E}
\pdfglyphtounicode{nabla}{2207}
\pdfglyphtounicode{negationslash}{0338}
\pdfglyphtounicode{nine}{0039}
\pdfglyphtounicode{nu}{03BD}
\pdfglyphtounicode{o}{006F}
\pdfglyphtounicode{omega}{03C9}
\pdfglyphtounicode{one}{0031}
\pdfglyphtounicode{p}{0070}
\pdfglyphtounicode{parenleft}{0028}
\pdfglyphtounicode{parenleftBigg}{0028 FE04}
\pdfglyphtounicode{parenleftbig}{0028 FE01}
\pdfglyphtounicode{parenleftbigg}{0028 FE03}
\pdfglyphtounicode{parenright}{0029}
\pdfglyphtounicode{parenrightBigg}{0029 FE04}
\pdfglyphtounicode{parenrightbig}{0029 FE01}
\pdfglyphtounicode{parenrightbigg}{0029 FE03}
\pdfglyphtounicode{partialdiff}{2202}
\pdfglyphtounicode{period}{002E}
\pdfglyphtounicode{periodcentered}{00B7}
\pdfglyphtounicode{phi}{03D5}
\pdfglyphtounicode{pi}{03C0}
\pdfglyphtounicode{plus}{002B}
\pdfglyphtounicode{prime}{2032}
\pdfglyphtounicode{propersubset}{2282}
\pdfglyphtounicode{psi}{03C8}
\pdfglyphtounicode{q}{0071}
\pdfglyphtounicode{quoteright}{2019}
\pdfglyphtounicode{r}{0072}
\pdfglyphtounicode{radical}{221A}
\pdfglyphtounicode{radicalBig}{221A FE02}
\pdfglyphtounicode{radicalbig}{221A FE01}
\pdfglyphtounicode{rho}{03C1}
\pdfglyphtounicode{s}{0073}
\pdfglyphtounicode{semicolon}{003B}
\pdfglyphtounicode{seven}{0037}
\pdfglyphtounicode{sharp}{266F}
\pdfglyphtounicode{sigma}{03C3}
\pdfglyphtounicode{six}{0036}
\pdfglyphtounicode{slash}{002F}
\pdfglyphtounicode{subsetdbl}{22D0}
\pdfglyphtounicode{t}{0074}
\pdfglyphtounicode{tau}{03C4}
\pdfglyphtounicode{theta}{03B8}
\pdfglyphtounicode{three}{0033}
\pdfglyphtounicode{two}{0032}
\pdfglyphtounicode{u}{0075}
\pdfglyphtounicode{v}{0076}
\pdfglyphtounicode{vextenddouble}{20E6}
\pdfglyphtounicode{w}{0077}
\pdfglyphtounicode{x}{0078}
\pdfglyphtounicode{xi}{03BE}
\pdfglyphtounicode{y}{0079}
\pdfglyphtounicode{z}{007A}
\pdfglyphtounicode{zero}{0030}
\pdfglyphtounicode{zeta}{03B6}
\hypersetup{pdfauthor={Yin Haining}}
\begin{document}
\maketitle
\begin{abstract}
We investigate the exact linearized, coupled poloidal--toroidal response in a circular pipe to the quadratic interaction of two prescribed, graph-compatible, toroidal histories. The histories are actual zero-initial-data solutions of a scalar toroidal equation driven by prescribed smooth annular poloidal potentials; their conditional input graph budgets are bounded uniformly in viscosity. For fixed Fourier labels, fixed interior resonance radius and smooth driving envelopes, equal signs of the axial frequencies permit an explicit compact, no-slip solenoidal resonant corrector. Its physical reduced graph and the original graph of the exact remainder are bounded by \(C\nu^{-2/3}\). For unequal opposite axial frequencies and a nonzero cross determinant, the reduced integrated graph has sharp order \(\nu^{-5/6}\) when the two nonnegative prescribed pulses satisfy an explicit retarded-time condition. This condition characterizes the nonzero leading-model zero-frequency witness and suffices for the physical sharp lower bound, even charging only a fixed interior collar and omitting the poloidal vorticity norm. The finite observation horizon is of order \(\nu^{-1/3}\); the proof uses a broad terminal Airy adjoint and odd cancellation of the leading curvature pairing in exact disk coordinates. These results separate two signs for a prescribed-drive family, not for arbitrary autonomous perturbations. They do not assert that these histories arise from small homogeneous data or small full poloidal forcing, and do not resolve a nonlinear transition threshold.
\end{abstract}

\section{Model and statements}
The pipe is the unit disk times the axial circle of length \(L_z>0\), fixed. Write \(r=|x_h|\), \(W(r)=1-r^2\), and use normalized Fourier factors \(e^{in\theta+i\ell z}\) with \(n\in\mathbb Z,\ell\in (2\pi/L_z)\mathbb Z\); their polar components are understood in the rotating frame. The linearized velocity equation is
\[
 \partial_\tau V+W\partial_zV-2r V_r e_z-\nu\Delta V+\nabla p=F,
 \qquad \operatorname{div}V=0,\quad V|_{r=1}=0 .
\]
All solutions below are regular at the axis and have zero initial value. All labels are fixed, independent of \(\nu\). At a label \((n,\ell)\) with \(n,\ell\ne0\) use
\[
 N=|n|,\quad L_\ell=|\ell|,\quad \kappa=(n^2+\ell^2r^2)^{1/2},\quad k=\kappa/r,
 \quad D_k=(\partial_r,k),\quad E=(\ell r e_\theta-n e_z)/\kappa .
\]
A toroidal field is \(u E\). If \(\Phi\) is the poloidal potential and \(\Omega\) the toroidal scalar, the reconstruction is
\begin{equation}\label{recon}
 (V_r,V_\theta,V_z)=
 (i\Phi/r,-n\Phi'/\kappa^2+\ell r\Omega,-\ell r\Phi'/\kappa^2-n\Omega).
\end{equation}
Here \(u=\kappa\Omega\) for the signed frame just defined. The operator notation is
\[
 T=\partial_{rr}+b_T\partial_r-k^2,\quad
 S_{\rm op}=\partial_{rr}+b_S\partial_r-k^2,\quad
 b_T=r^{-1}-2\kappa'/\kappa,\quad b_S=r^{-1}+2\kappa'/\kappa,
\]
\begin{gather*}
 W_p=T\Phi,\quad Q=\partial_\tau+i\ell W,\quad c_1=4n^2/\kappa^2,\\
 H=-\kappa S_{\rm op}\kappa^{-1}
 =-\partial_{rr}-r^{-1}\partial_r+k^2+P,\\
 P=(r^2+2(n/\ell)^2)/(r^2+(n/\ell)^2)^2 .
\end{gather*}
The potential \(P\) is positive, bounded and smooth for each fixed nonzero pair. The boundary conditions for coupled unknowns are \(\Phi(1)=\Phi'(1)=\Omega(1)=0\). The scalar drive uses wall-zero \(u\).

For a fixed small \(b_0>0\), common to the finitely many modes, put \(b=b_0\sqrt\nu\) and let
\[
 [f]=\norm{e^{b\tau}f}_{L^2_{\tau}L^2(0,1;\dd r)}.
\]
The brackets are on the whole positive time axis unless an interval is specified. Spatial norms without a subscript below mean \(L^2(\dd r)\). We use the physical spaces of Chen--Masmoudi--Wei--Zhang \cite{CMWZ}:
\[
 \norm F_{\Y}=\norm{(w(1,\mathcal A,r\partial_z)F_h,rw\partial_zF_3)}_{L^2},
 \quad w=r^{-1/2},\quad\mathcal A=\partial_\theta
\]
with Cartesian angular derivative and physical \(L^2\) measure; similarly
\[
 \norm V_\X=\norm{\begin{pmatrix}
 (w/r)(\mathcal A^2,r\partial_z,r^2\partial_z^2)V_h\\
 w(1,\mathcal A,r\partial_z)\partial_zV_3
 \end{pmatrix}}_{L^2}.
\]
At each fixed label use the original low graphs
\begin{align}
 \Pp(\Phi,W_p)&=(\nu L_\ell)^{1/4}[W_p]+\sqrt\nu[kW_p]
   +\nu^{5/6}L_\ell^{2/3}[W_p']
   +\sqrt{L_\ell}[\sqrt\kappa D_k\Phi]
   +\sup_\tau\norm{e^{b\tau}\rho W_p},\label{pgraph}\\
 \Oo(\Omega)&=L_\ell\sup_\tau\norm{e^{b\tau}\kappa^2\Omega}
   +\sqrt\nu L_\ell[\kappa^2D_k\Omega]
   +\nu^{5/6}L_\ell^{5/3}[r\kappa S_{\rm op}\Omega],\label{ograph}\\
 \rho&=\min(1,\kappa(1)(1-r)).\notag
\end{align}
In particular the reduced integrated norm
\[
 \mathcal R_b(\Phi,\Omega)=[D_k\Phi]+\sqrt\nu[D_k\Omega]
\]
is bounded by these original graphs with a fixed-label constant.

Fix \(r_0\in(0,1)\) and real smooth annular cutoffs \(\eta_i\in C_c^\infty((0,1))\), equal to one near \(r_0\). Let \(a_i\in C_c^\infty((1,2))\) be fixed, and put
\[
 \delta=\nu^{1/3},\quad W_0=W(r_0),\qquad
 g_i=\delta^{1/2}a_i(\delta\tau)\eta_i(r)e^{-i\ell_iW_0\tau}.
\]
Let \(u_i\) be the actual causal scalar solution
\begin{equation}\label{input}
 (\partial_\tau+i\ell_iW+\nu H_i)u_i=g_i .
\end{equation}
In a positive axial mode \(g_i\) is exactly the original shear drive \(-2in_i\Phi_i/\kappa_i\), so the prescribed potential is \(\Phi_i=i\kappa_i g_i/(2n_i)\). For the negative input used below, take the positive mirror label with negated envelope and conjugate the entire physical mode. Since \(E_{-n,-\ell}=-E_{n,\ell}\), the signed scalar coefficient is the negative of that conjugate, precisely the solution of \eqref{input} at the negative label with the desired positive envelope. These conventions give true unit-frame coefficients, not a sign-independent replacement of the modal convection. The potentials are clamped and smooth, with compact annular support, and \(\Pp(\Phi_i,T_i\Phi_i)=O(1)\), \([D_{k_i}g_i]=O(1)\): all fixed radial derivatives are \(O(\delta^{1/2})\) on time support of length \(O(\delta^{-1})\), with bounded weight there. The strong scalar drive estimates in Section~\ref{imports} apply. We never assert that the prescribed potentials solve the homogeneous poloidal equation or that their full driving force is small.

At output \(o=a+b=(n_o,\ell_o)\), \(n_o,\ell_o\ne0\), take \(F\) to be only the negative symmetrized convection of \(u_aE_a\) and \(u_bE_b\) at their sum. Let \(V_o\) be the true causal full coupled linear output to this force, and \((\Phi_o,\Omega_o,W_{p,o})\) its scalars. Adding conjugates makes input physical fields real; we study the specified pair contribution without assumptions on other terms.

\begin{theorem}[Same axial sign]\label{same}
Suppose both input axial frequencies are positive (negative equal signs follow by conjugation), and all three angular labels are nonzero. For sufficiently small viscosity there is an explicit compact annular solenoidal corrector \(V_c\), with zero initial value and full no-slip boundary conditions, satisfying
\begin{align*}
 [D_{k_o}\Phi_c]&\le C\delta^{-2},\\
 \sup_\tau\norm{e^{b\tau}V_c}_\X+
 \sqrt\nu\norm{e^{b\tau}\nabla V_c}_{L^2_\tau\X}
 +\Oo(\Omega_c)&\le C\delta^{-3/2},\\
 \Pp(\Phi_o-\Phi_c,W_{p,o}-T_o\Phi_c)+\Oo(\Omega_o-\Omega_c)
 &\le C\delta^{-2}.
\end{align*}
Consequently \(\sup_\tau\norm{e^{b\tau}V_o}_\X+\mathcal R_b(\Phi_o,\Omega_o)\le C\nu^{-2/3}\).
\end{theorem}
\begin{theorem}[Opposite axial signs and pulse timing]\label{opposite}
Assume all input and output angular and axial labels are fixed and nonzero; the axial inputs have opposite signs and unequal magnitudes, and \(\Delta=n_b\ell_a-n_a\ell_b\ne0\).
After reordering and, if needed, simultaneous signed conjugation, orient them as
\(\ell_a>0>\ell_b\), \(\ell_a>|\ell_b|\).
Set
\[
 d_a=-\ell_a W'(r_0),\qquad d_b=\ell_b W'(r_0),
 \qquad d=d_a-d_b>0 .
\]
Use real nonnegative envelopes \(a_a,a_b\in C_c^\infty((1,2))\), not necessarily identical. Let \(S_0>2\) be fixed. The global bound \(\mathcal R_b(\Phi_o,\Omega_o)\le C\nu^{-5/6}\) holds for sufficiently small \(\nu\).
If there are times \(t_a,t_b\in(1,2)\) such that
\begin{equation}\label{timing}
 a_a(t_a)>0,\quad a_b(t_b)>0,\quad t_a>t_b,\qquad
 s_*=\frac{d_a t_a-d_b t_b}{d}<S_0 ,
\end{equation}
then for every fixed interior radial interval \(J_{\rm rad}\Subset(0,1)\) containing a neighborhood of \(r_0\),
\begin{align*}
 c\nu^{-5/6}
 &\le \norm{D_{k_o}\Phi_o}_{L^2((0,S_0/\delta)\times J_{\rm rad},\dd\tau\dd r)}
 +\sqrt\nu\norm{D_{k_o}\Omega_o}_{L^2((0,S_0/\delta)\times J_{\rm rad},\dd\tau\dd r)}\\
 &\le \mathcal R_b(\Phi_o,\Omega_o)\le C\nu^{-5/6}
\end{align*}
for some \(c,C>0\) independent of sufficiently small \(\nu\).
More precisely, the leading-model density \(z_*(s,0)\), defined in Section~\ref{sec:opposite}, is nonzero at a fixed \(s>0\) if and only if positive pulse times \(t_a>t_b\) as in \eqref{timing} exist with \(s_*=s\) (without a horizon restriction on this pointwise assertion). Failure of the witness does not imply an improved physical upper bound. Constants may depend on the labels, profiles, \(r_0\), \(S_0\) and \(J_{\rm rad}\).
\end{theorem}
\begin{remark}[Overlapping and separated pulses]
If the positive open pulse sets overlap, choose sufficiently close times in the overlap with \(t_a>t_b\) to obtain \(s_*<S_0\). Some separated pulses also satisfy \eqref{timing}, when a positive time of the greater-magnitude input is later than a positive time of the other and the resulting \(s_*\) lies below the horizon. In particular the concrete pair
\(a=(1,2L), b=(1,-L), o=(2,L)\), with \(L>0\) a fixed axial lattice frequency and a common nonnegative envelope positive on an open interval, meets the hypotheses for every \(S_0>2\).
Equal magnitudes, zero output, \(\Delta=0\), and sign-changing or complex envelopes in the timing criterion are excluded.
\end{remark}
\begin{proposition}[Old graph obstruction]\label{old}
For the same-sign pair \(a=(1,L),b=(2,L),o=(3,2L)\), where \(L>0\) is a fixed axial lattice frequency, and a common nonnegative envelope positive on an open interval in \((1,2)\), the time-integrated raw-force norm \(\|e^{b\tau}\|F+\nabla q\|_{\Y}\|_{L^2_\tau}\) in every scalar-pressure gauge is at least \(c\nu^{-1/3}\). The actual original integrated graph (the integrated parts of \(\Pp,\Oo\)) is at least \(c\nu^{-3/4}\), although Theorem~\ref{same} controls the reduced norm at the critical scale. Thus dropping the old vorticity charge changes the estimate in this example.
\end{proposition}
All constants may depend on fixed labels, profiles, period and interior radius. These are claims about the chosen resonant histories and exact linear quadratic-pair responses. There is no assertion uniform over labels, arbitrary drives, spatial axis or wall-resonant inputs, general nonlinear closure, or nonlinear instability.

\section{Imported estimates and exact forces}\label{imports}
The exact original coupled equations, as in \cite[Lemma 14.5, Eq.\ (14.7)]{CMWZ}, are
\begin{align}
 (\nu T-Q)W_p&=g_1'+g_2+i\ell c_1\Phi+2\nu n\ell T\Omega,\label{c1}\\
 (Q-\nu S_{\rm op})\Omega&=\chi-2in\Phi/\kappa^2+2\nu n\ell W_p/\kappa^4.\label{c2}
\end{align}
By the same lemma, Step 4, a rough triple \(g_1,g_2,\chi\) is realized by the physical force
\[
 F_r=i(g_2-b_Tg_1)/(rk^2),\quad
 F_\theta=ng_1/\kappa^2+\ell r\chi,\quad
 F_z=\ell r g_1/\kappa^2-n\chi.
\]
Its \(\Y\) norm is bounded by the triple norm
\(\norm{(g_1,g_2/k,L_\ell r\kappa\chi)}\), and conversely the original force yields such a triple with this norm bounded by \(C\norm F_\Y\).
We use \cite[Lemmas 19.4, 19.5, 19.7, 19.12]{CMWZ} (radial measure exponent \(s=1/2\), hence \(\dd r\)). For a low mode \(\nu L_\ell^2\le2\) and zero initial data, these give
\begin{equation}\label{rough}
 \Pp+\Oo\le C\nu^{-1/2}[(g_1,g_2/k,L_\ell r\kappa\chi)],
 \qquad \sup_\tau\norm{e^{b\tau}V}_\X\le C(\Pp+\Oo).
\end{equation}
Here all finitely many fixed labels are low for small \(\nu\). We only use flat linear estimates, not nonlinear results or assumptions about poloidal histories of a genuine autonomous solution.

For the scalar \eqref{input}, the strong-drive estimates \cite[Lemmas 14.14, 19.3]{CMWZ}, \cite[Eq.\ (22), (24)]{Meng} in the fixed-label, fixed-nonzero-pitch case give
\begin{equation}\label{strong}
\begin{gathered}
 \sup_\tau\norm{e^{b\tau}u}\le C E,\quad
 [D_ku]\le C\nu^{-1/2}E,\quad [ru]\le C\nu^{-1/6}E,\\
 \sup_\tau\norm{e^{b\tau}D_ku}\le C\nu^{-1/3}E,\qquad E=[D_kg].
\end{gathered}
\end{equation}
We recall the last step to specify the input precisely. For \(p=u'-Nu/r\), differentiation gives the raised equation with \(H_{N+1}\) (replace \(N^2\) by \((N+1)^2\), keep \(P\)), force \(g'-Ng/r+2i\ell ru-\nu P'u\), and the wall condition \(p'(1)=-(N+1)p(1)\) since \(g(1)=u(1)=0\). Its \(\dd r\) real energy is coercive, with positive wall contribution \(N+1-1/2\). The source pairing integrated in time is bounded by \(C(E+[ru]+\nu[u]) [p]\le C\nu^{-2/3}E^2\), using the first three estimates and \([u]\le C[D_ku]\). The weight term \(b[p]^2\le C\nu^{-1/2}E^2\) is smaller. Zero initial data give \(\sup\norm{e^{b\tau}p}\le C\nu^{-1/3}E\). The wall inversion
\(u(r)/r=-\int_1^{1/r} t^{-N}p(rt)\dd t\)
and Minkowski give \(\norm{u/r}\le (N-1/2)^{-1}\norm p\), whence \(D_ku\) is controlled. This also specifies why wall-zero forcing is used. The scalar wall inequality \(\sup_r|u|^2\le2\norm u\norm{u'}\) then gives
\begin{equation}\label{sup}
 \sup_{\tau,r}|e^{b\tau} u_i|\le C\delta^{-1/2}.
\end{equation}

We will use one scalar rough estimate in the same radial measure, recorded with a proof.
\begin{lemma}\label{direct}
For any fixed nonzero \(n,\ell\), the causal zero-data scalar solution to \((\partial_\tau+i\ell W+\nu H)f=g\) satisfies \([f]\le C\nu^{-1/2}[g]\) for sufficiently small \(\nu\) and small common \(b_0\).
\end{lemma}
\begin{proof}
Use the regular zero-wall form domain \(\norm{D_k f}<\infty\) in \(L^2(\dd r)\). The form of \(H\) is \(\int(f'\overline h'-f'\overline h/r+(k^2+P)f\overline h)\dd r\), whose real part at \(h=f\) is \(\norm{f'}^2+(N^2-1/2)\norm{f/r}^2+\ell^2\norm f^2+\int P|f|^2\dd r\). Boundary terms vanish by form density. Set \(\lambda=\nu^{1/2}|\ell|^{1/2}\), \(d=(\nu/|\ell|)^{1/4}\), so \(\nu=d^2\lambda\) and \(|\ell|d^2=\lambda\). On the imaginary temporal line, \(B=\omega+\ell W\) is monotone. Choose a real bounded signed ramp \(\zeta\) of slope \(O(d^{-1})\) about the critical radius clipped to \([0,1]\); outside its interval of length \(O(d)\), \(\zeta B=|B|\ge c\lambda\), and everywhere \(\zeta B\ge0\). This holds also if no root exists, since \(W=1-r^2\). The real energy gives \(\nu\norm{D_k f}^2\le C\norm g\norm f\). The imaginary test against \(\zeta f\) gives
\[
 \lambda\norm{f}_{\rm far}^2\le C(\norm g\norm f+\nu\norm{D_k f}^2+
                    \nu d^{-1}\norm{f'}\norm f).
\]
The nonsymmetric radial drift imaginary term is bounded by \(\nu\norm{f'}\norm{f/r}\), so does not change this estimate. On the near interval \(\norm f_{\rm near}^2\le Cd\norm f\norm{f'}\) by the wall inequality. Combining and using \(d^2=\nu/\lambda\), Young's inequality yields \(\lambda\norm f^2\le C\norm g\norm f\). Existence follows from the coercive sectorial form at fixed positive \(\nu\). Plancherel gives the estimate on the causal zero-data response; for rigor at a finite horizon first extend sources by zero (the real coercivity gives integrability for fixed viscosity). The weighted solution satisfies the unweighted equation with the extra term \(bf\); on finite intervals absorb it since \(b/\lambda\) is a sufficiently small fixed number. Let the horizon increase. Thus \([f]\le C\lambda^{-1}[g]\), as asserted at fixed \(\ell\).
\end{proof}

The exact quadratic cross force can be computed by differentiating the rotating physical frame. Put \(\Delta=n_b\ell_a-n_a\ell_b\) and \(U=u_a u_b\). The negative symmetrized convection is
\[
 F_r=2\ell_a\ell_b rU/(\kappa_a\kappa_b),\qquad
 F_\theta e_\theta+F_z e_z=
 -i\Delta[(\ell_b-\ell_a)r e_\theta-(n_b-n_a)e_z]U/(\kappa_a\kappa_b).
\]
Indeed the angular and axial derivatives of the target contribute the signed factor \(\ell_a n_b-n_a\ell_b\), and differentiating \(e_\theta\) once supplies the radial term for both ordered convective products. Therefore, by \eqref{c1}--\eqref{c2}, at the output
\begin{align}
 g_1&=n_oF_\theta+\ell_o rF_z=C(r)U,\quad C(r)=2ir\Delta^2/(\kappa_a\kappa_b),\notag\\
 g_2&=b_Tg_1-ir k_o^2F_r=B(r)U,\notag\\
 \chi&=(\ell_o rF_\theta-n_oF_z)/\kappa_o^2=D(r)U,\quad
 D(r)=-i\Delta(\kappa_b^2-\kappa_a^2)/(\kappa_a\kappa_b\kappa_o^2).\label{coeff}
\end{align}
All three scalar coefficients are bounded on the physical disk, since \(C=O(r)\), the radial force coefficient is \(O(r)\) and \(b_T=O(r^{-1}),k_o^2=O(r^{-2})\) at the axis. Both \(1/k_o\) and \(L_or\kappa_o\) are bounded. In particular the rough-triple error for an error in \(U\) is at most its bracket times a fixed constant, without differentiating that error.

\section{A quantitative parametrix for the actual inputs}\label{sec:input}
Throughout choose
\[
 s=\delta\tau,\qquad
 y=\frac{W(r)-W_0}{\delta W'(r_0)}
   =\frac{r^2-r_0^2}{2r_0\delta},\quad m=r/r_0,\qquad A_i=\ell_iW'(r_0).
\]
On each fixed interior annulus containing \(r_0\),
\(y_r=m/\delta\), \(\dd\tau\dd r=m^{-1}\dd s\dd y\),
\(m\asymp1\), \(m^2-1=2\delta y/r_0\), and \(|r-r_0|\le C\delta|y|\).
In particular the shear phase is exact, rather than a linear approximation with a global Taylor error.

Extend \(a_i\) by zero and define
\begin{equation}\label{Ai}
 U_i(s,y)=\int_0^\infty a_i(s-t)
 e^{-iA_i t y-A_i^2t^3/3}\dd t,\qquad
 u_{i,c}=\delta^{-1/2}\eta_i(r)e^{-i\ell_iW_0\tau}U_i(s,y).
\end{equation}
Then \((\partial_s-\partial_{yy}+iA_i y)U_i=a_i(s)\) by integration in \(t\), and \(U_i=0\) before \(s=1\). For all fixed \(j,k\ge0\),
\begin{equation}\label{profile}
 |\partial_s^k\partial_y^j U_i(s,y)|\le C_{j,k}e^{-c s^3}\langle y\rangle^{-1-j},\quad s\ge0
\end{equation}
with \(\langle y\rangle=(1+y^2)^{1/2}\). Indeed the time-integrand and its derivatives decay like \(e^{-c t^3}\) and are supported where \(s-t\in[1,2]\); repeated integration by parts in \(t\) of \(t^j a_i(s-t)e^{-A_i^2t^3/3}\) gives the spatial decay. Its boundary terms vanish through order \(j-1\). The argument applies to either sign.

The exact residual of the compact physical input approximant is
\begin{align*}
 &(\partial_\tau+i\ell_iW+\nu H_i)u_{i,c}-g_i\\
 &\quad=e^{-i\ell_iW_0\tau}\delta^{1/2}
 \big\{\eta_i(1-m^2)U_{i,yy}
 -\delta(2\eta_i'm+\eta_i m'+r^{-1}\eta_i m)U_{i,y}\\
 &\hspace{42mm}+\delta^2(-\eta_i''-r^{-1}\eta_i'+(k_i^2+P_i)\eta_i)U_i\big\}.
\end{align*}
Inside the common compact annuli these three terms, with the factor \(\delta^{1/2}\) removed, are bounded by \(C\delta e^{-cs^3}(|y|\langle y\rangle^{-3}+\langle y\rangle^{-2}+\delta\langle y\rangle^{-1})\). Hence the residual bracket is \(O(\delta^{3/2})\), including the time weight \(e^{b_0\delta^{1/2}s}\). Lemma~\ref{direct}, with \(\nu^{-1/2}=\delta^{-3/2}\), gives
\begin{equation}\label{error}
 [u_i-u_{i,c}]\le C.
\end{equation}
Both approximants and exact solutions have zero initial data, true wall trace and axis regularity; no replacement of the physical boundary by a whole-line boundary was made. The actual supremum \eqref{sup} and explicit approximant supremum imply
\begin{equation}\label{product}
 [u_a u_b-u_{a,c}u_{b,c}]\le C\delta^{-1/2}.
\end{equation}
Each factorization uses a weighted bracket on one factor and the unweighted supremum on the other. This is a global quantitative product estimate, not just a local rescaled limit. Write \(\eta=\eta_a\eta_b\), \(V_*=U_a U_b\) and \(\omega=\ell_oW_0\); the approximate product is
\[
 u_{a,c}u_{b,c}=\delta^{-1}\eta(r)e^{-i\omega\tau}V_*(s,y).
\]
Its bracket is \(O(\delta^{-1})\) by \eqref{profile}. Thus the exact product is also \(O(\delta^{-1})\); \eqref{rough}, \eqref{coeff} give the general upper bound \(C\delta^{-5/2}\) on the original coupled graph. The sharper equal-sign result below is not obtained from this rough source estimate alone.

\section{Equal signs: localized double primitive and exact corrector}
Assume first \(\ell_a,\ell_b>0\), and put \(d_i=-A_i>0,\ d=d_a+d_b=-\ell_o W'(r_0)>0\).
Use inverse Fourier convention \(Z(s,y)=\int z(s,\xi)e^{i\xi y}\dd\xi\). The density for \(U_i\) is
\[
 u_i^\sharp(s,\xi)=d_i^{-1}a_i(s-\xi/d_i)e^{-\xi^3/(3d_i)}\quad(\xi\ge0).
\]
The density \(v(s,\xi)=\int_0^\xi u_a^\sharp(s,\zeta)u_b^\sharp(s,\xi-\zeta)\dd\zeta\) of \(V_*\) vanishes smoothly at least to order one at zero: rescale the integral to \([0,1]\). The support condition \(s-\xi/d\in[1,2]\) follows by taking the weighted average of the input conditions with weights \(d_i/d\). All derivatives on the half-line decay like polynomials times \(e^{-c\xi^3}\), since \(\zeta^3+(\xi-\zeta)^3\ge\xi^3/4\); this persists on differentiation, including at endpoints. On the support \(\xi\ge d(s-2)\).

For a smooth source density \(f\) of the same support and derivative decay, the causal Airy inverse is
\[
 (\mathcal Rf)(s,\xi)=\frac1d\int_0^\xi
 e^{-(\xi^3-\zeta^3)/(3d)}
 f(s-(\xi-\zeta)/d,\zeta)\dd\zeta .
\]
It satisfies \((\partial_s+d\partial_\xi+\xi^2)\mathcal Rf=f\) with zero entry at \(\xi=0\); support is preserved along characteristics. Its derivatives have the same polynomial-exponential bounds by direct differentiation and
\(e^{-(\xi^3-\zeta^3)/(3d)} e^{-c\zeta^3}\le e^{-c_*\xi^3}\) with \(c_*=\min(c,1/(3d))\). If \(f=\xi^j f_1\) smoothly at zero then \(\mathcal Rf\) vanishes to order \(j+1\), by \(\zeta=t\xi\).
Let \(C_0=C(r_0),D_0=D(r_0),\kappa_0=\kappa_o(r_0)\) and define
\[
 w=\mathcal R(-C_0i\xi v),\qquad p=-w/\xi^2,\qquad
 q=\mathcal R(D_0v-2in_o p/\kappa_0^2).
\]
These are smooth and vanish at zero to orders at least \(3,1,2\), respectively. Write their inverse Fourier profiles as \(\mathcal W,\mathcal F,\mathcal O_*\). With \(\Lcal=\partial_s-\partial_{yy}+iA_o y\), \(A_o=\ell_o W'(r_0)\), the exact profile equations are
\begin{equation}\label{profileeq}
 \mathcal F_{yy}=\mathcal W,\quad
 \Lcal\mathcal W=-C_0 V_{*,y},\quad
 \Lcal\mathcal O_*=D_0V_*-2in_o\mathcal F/\kappa_0^2 .
\end{equation}
The Fourier integration by parts has no zero-frequency boundary term because the densities for inverse profiles vanish at zero. In particular a double primitive exists as an actual localized profile, rather than a formal division by \(\xi^2\) of a nonvanishing mode.

For each \(Z=U_i,V_*,\mathcal W,\mathcal F,\mathcal O_*\) the associated order at zero is \(j=0,1,3,1,2\), respectively. Integration by parts \(j+h+1\) times in \(\xi\), after multiplying the density by \((i\xi)^h\), proves
\begin{equation}\label{decay}
 |\partial_s^k\partial_y^hZ|\le Ce^{-cs^3}\langle y\rangle^{-j-1-h}.
\end{equation}
All remaining boundary values and the final integral are controlled by the stated derivative decay and the support restriction. The estimates in particular give \(y\mathcal F,yV_*\in L^2(\dd y)\), \(y\mathcal F_y,yV_{*,y}\in L^1(\dd y)\), uniformly with time decay.

Define the physical corrector by
\begin{equation}\label{corrector}
 \Phi_c=\delta^{-1}\eta e^{-i\omega\tau}\mathcal F,\qquad
 \Omega_c=\delta^{-2}\eta e^{-i\omega\tau}\mathcal O_*.
\end{equation}
The reconstruction \eqref{recon} makes it exactly solenoidal, compact annular, no-slip and zero initial. Its exact \(W_{p,c}=T\Phi_c\) is
\[
 e^{-i\omega\tau}(\delta^{-3}A_0\mathcal W+
       \delta^{-2}A_1\mathcal F_y+\delta^{-1}A_2\mathcal F)
\]
where \(A_0=\eta m^2\), \(A_1=2\eta'm+\eta m'+b_T\eta m\), \(A_2=\eta''+b_T\eta'-k^2\eta\).
The following exact differentiation identity for a compact coefficient \(A(r)\) and profile \(Z\) will account for every residual:
\begin{align}
 (\nu T-Q)(\delta^j A Z e^{-i\omega\tau})=
 e^{-i\omega\tau}\delta^{j+1}\{&
 -A\Lcal Z+A(m^2-1)Z_{yy}\notag\\
 &+\delta(2A'm+A m'+b_T A m)Z_y
 +\delta^2(A''+b_TA'-k^2A)Z\}.\label{ident}
\end{align}
For \(Q-\nu S_{\rm op}\) reverse signs and replace \(b_T\) by \(b_S\).

\paragraph{First residual.}
Subtract the leading approximate product force and both exact coupling terms:
\begin{align*}
 R_g=(\nu T-Q)W_{p,c}
 &-\partial_r(C\eta\delta^{-1}e^{-i\omega\tau}V_*)
   - B\eta\delta^{-1}e^{-i\omega\tau}V_*\\
 &-i\ell c_1\Phi_c-2\nu n\ell T\Omega_c .
\end{align*}
All coefficients here refer to the output mode. By \eqref{ident} and \eqref{profileeq}, the \(\delta^{-2}\) terms in the first forcing derivative cancel at \(r_0\): the remaining coefficient is \(A_0C_0-C(r)\eta m=\eta m(m C_0-C(r))=O(\delta|y|)\), multiplying \(V_{*,y}\). The diffusion discrepancy \(\delta^{-2}A_0(m^2-1)\mathcal W_{yy}\) likewise has bound \(C\delta^{-1}|y\mathcal W_{yy}|\). The other coefficients at prefactor \(\delta^{-1}\) or larger negative powers after cancellation are as follows: drift of \(A_0\mathcal W\) multiplies \(\mathcal W_y\); the contribution of \(A_1\mathcal F_y\) involves \(\Lcal\mathcal F_y,\mathcal F_{yyy}\) and hence \(y\mathcal F_y\); the lower product derivative and \(g_2\) involve \(V_*\); curvature involves \(\mathcal F\); coupling through \(T\Omega_c\) involves \(\mathcal O_{*,yy}\) since \(\nu\delta^{-4}=\delta^{-1}\). Each listed profile is \(L^1_y\) with time decay by \eqref{decay}. Every remaining term from \eqref{ident} has prefactor \(\delta^0\) or positive powers, bounded in weighted \(L^2_{\tau,r}\) by the profile estimates; in particular the \(A_2\mathcal F\) term involves \(y\mathcal F\in L^2_y\), not an asserted \(L^1_y\) bound on that expression. Thus, with \(\dd r=\delta m^{-1}\dd y\),
\[
 \norm{e^{b\tau}R_g}_{L^2_\tau L^1(\dd r)}\le C\delta^{-1/2}.
\]
To feed this into the original triple choose a fixed smooth compact annular function \(\zeta=1\) on the support of \(R_g\). Let
\(h_1=\zeta(r)\int_0^r R_g(\tau,v)\dd v\),
\(h_2=-\zeta'(r)\int_0^r R_g(\tau,v)\dd v\).
Then \(h_1'+h_2=R_g\) exactly with compact support, and
\([(h_1,h_2/k)]\le C\delta^{-1/2}\). This is an actual original rough source estimate on the residual, not on the leading TT product.

\paragraph{Second residual.}
For
\[
 R_\chi=(Q-\nu S_{\rm op})\Omega_c
     -D\eta\delta^{-1}e^{-i\omega\tau}V_*
     +2in\Phi_c/\kappa^2-2\nu n\ell W_{p,c}/\kappa^4
\]
the profile equation for \(\mathcal O_*\) cancels the \(\delta^{-1}\) expression at \(r_0\). Coefficient variation produces \(O(\delta|y|)\), so unmatched terms cost \(C(|yV_*|+|y\mathcal F|)\). The diffusion discrepancy costs \(C|y\mathcal O_{*,yy}|\), lower spatial terms \(\mathcal O_{*,y},\mathcal O_*\), and coupling through \(W_{p,c}\) costs \(O(1)\mathcal W\) plus smaller terms, since \(\nu\delta^{-3}=1\). Each is weighted \(L^2_{\tau,r}\)-bounded by \eqref{decay}. Therefore \([L_\ell r\kappa R_\chi]\le C\).

Combine these two residuals and the actual product difference \eqref{product} in the original rough triple of \eqref{rough}. The exact difference \(V_o-V_c\) solves the original coupled problem with this triple of cost \(O(\delta^{-1/2})\). Consequently its \(\Pp+\Oo\) graph is \(O(\nu^{-1/2}\delta^{-1/2})=O(\delta^{-2})\).

\paragraph{Corrector norm.}
The compact interior support means every fixed-mode spatial coefficient in \(\X\) is bounded. Each \(r\)-derivative introduces at most \(\delta^{-1}\); spatial \(L^2\) at a fixed \(s\) gains \(\delta^{1/2}\), while integrated \(\dd r\dd\tau\) corresponds to \(\dd y\dd s\) up to bounded factors. Formula \eqref{corrector} and \eqref{decay} give \([D_k\Phi_c]\le C\delta^{-2}\). Reconstruction yields \(\sup_\tau\norm{e^{b\tau}V_c}_\X\le C\delta^{-3/2}\), \(\sqrt\nu\norm{e^{b\tau}\nabla V_c}_{L^2_\tau\X}\le C\delta^{3/2}\delta^{-3}=C\delta^{-3/2}\). The three toroidal graph terms are \(O(\delta^{-3/2})\): the supremum uses amplitude \(\delta^{-2}\) and volume gain, the derivative has factor \(\delta^{3/2}\delta^{-3}\), and the last term has \(\delta^{5/2}\delta^{-4}\). This proves Theorem~\ref{same}, by adding the remainder and using \eqref{rough}. In contrast, \([W_{p,c}]\le C\delta^{-3}\); for the common-envelope pair of Proposition~\ref{old}, \(C_0\ne0\), \(V_*(s,0)>0\) on an interval and \(V_*\to0\) at large \(|y|\). Thus \(\mathcal W\not\equiv0\) by \eqref{profileeq} and the leading rescaled corrector vorticity converges to it locally, proving \([W_{p,c}]\ge c\delta^{-3}\). A reduced physical graph need not charge this vorticity packet.

\section{Opposite signs: the quantitative reduced-graph lower bound}\label{sec:opposite}
We retain the exact input approximation of Section~\ref{sec:input}, now for Theorem~\ref{opposite}, with \(A_a=-d_a<0\), \(A_b=d_b>0\), \(A_o=-d<0\). To justify the orientation, simultaneously conjugating both physical modes changes their labels to their negatives; both signed scalars become negative conjugates, since \(E_{-n,-\ell}=-E_{n,\ell}\). Multiplying both physical inputs by \(-1\) restores nonnegative envelopes in the new signed scalar convention without changing the bilinear force. The output is the conjugate of the original pair response and all norms are preserved. Thus the timing order follows the greater-magnitude input after orientation.

The upper bound in Theorem~\ref{opposite} was already established by the actual global product estimate and \eqref{rough} at the end of Section~\ref{sec:input}; no frequency ratio or common envelope was used. It remains to establish the timing witness and the finite-time local lower bound.

\subsection{Exact scaled equations without vorticity control}
Fix \(J_{\rm rad}\) as in Theorem~\ref{opposite} and put \(Q_{\rm rad}=(0,S_0/\delta)\times J_{\rm rad}\) with measure \(\dd\tau\dd r\). Write
\[
 M_\delta=\delta^2\big(\norm{D_k\Phi}_{L^2(Q_{\rm rad})}
                +\delta^{3/2}\norm{D_k\Omega}_{L^2(Q_{\rm rad})}\big)
\]
with unweighted time norms and suppress output subscripts. If it is infinite the claimed lower is immediate. Choose fixed \(\rho_0>0\) sufficiently small that \(|\delta y|<4\rho_0\) corresponds to a fixed interior physical collar lying strictly inside \(J_{\rm rad}\). On this collar let
\[
 p_\delta=\delta^2m^{-1}e^{i\omega\tau}\Phi_r,\quad
 K_\delta=\delta^2e^{i\omega\tau}\Phi,\quad
 w_\delta=\delta^3e^{i\omega\tau}W_p.
\]
The scaled measure is \(\dd s\dd y=m\dd\tau\dd r\); \(m\) and \(k\) are bounded above and below on the collar. We obtain
\begin{equation}\label{MK}
 \norm{p_\delta}_2+\norm{K_\delta}_2\le CM_\delta,\quad
 K_{\delta,y}=\delta p_\delta,\quad
 w_\delta=m^2p_{\delta,y}+\delta a(r)p_\delta-\delta k^2 K_\delta,
 \qquad a(r)=m'+b_Tm .
\end{equation}
All scaled norms here run over \(0<s<S_0\) on the symmetric collar. For each \(s\) the interval has length comparable to \(\delta^{-1}\); integrate the derivative of \(|K_\delta|^2\) from a point of at most mean-square value to deduce
\[
 \norm{K_\delta(s)}_\infty^2\le C\delta\norm{K_\delta(s)}_2^2+
 2\norm{K_\delta(s)}_2\norm{K_{\delta,y}(s)}_2.
\]
Cauchy--Schwarz in \(s\) gives \(\norm{K_\delta}_{L^2_sL^\infty_y}\le C\sqrt\delta M_\delta\). Also
\begin{equation}\label{Ktrace}
 |K_\delta(s,y)-K_\delta(s,0)|\le\delta\sqrt{|y|}\norm{p_\delta(s)}_2
\end{equation}
for almost every \(s\). By integrating \(p_{\delta,y}\) once in \eqref{MK}, for any compact collar test \(h\) (Hermitian pairings),
\begin{equation}\label{weakw}
 |\ip{w_\delta}{h}|\le CM_\delta(\norm{h_y}_2+\delta\norm h_2).
\end{equation}
No norm of \(W_p\) is charged.

The actual first equation \eqref{c1}, with \(G_\delta=\delta^2e^{i\omega\tau}(g_1'+g_2)\), scales exactly to
\begin{align}
 -\Lcal w_\delta+(m^2-1)w_{\delta,yy}+\delta a(r)w_{\delta,y}
 -\delta^2 k^2w_\delta
 &=G_\delta+i\ell c_1K_\delta
 +\delta^2 e^{i\omega\tau}\,2\nu n\ell T\Omega,\label{scaled}
\end{align}
where \(\Lcal=\partial_s-\partial_{yy}+iA_o y\), \(A_o=-d\); the factor \(e^{i\omega\tau}\) cancels the constant shear exactly. Fixed coefficient \(y\)-derivatives of order \(j\) are \(O(\delta^j)\), and \(m^2-1=2\delta y/r_0\).

\subsection{Exact timing witness and the broad terminal adjoint}
Changing variables in \eqref{Ai} gives the two inverse Fourier densities
\begin{align*}
 u_a^\sharp(s',\xi)&=d_a^{-1}a_a(s'-\xi/d_a)e^{-\xi^3/(3d_a)}, &&\xi>0,\\
 u_b^\sharp(s',\xi)&=d_b^{-1}a_b(s'+\xi/d_b)e^{\xi^3/(3d_b)}, &&\xi<0,
\end{align*}
zero off the respective half-lines; endpoint values do not affect convolution. Their convolution \(v(s',\zeta)\), the density of \(V_*=U_aU_b\), is nonnegative, bounded and jointly continuous with bounded frequency support over compact time intervals. Indeed the integrands are bounded on those intervals and half-line endpoints affect only a null set of convolution variables, so dominated convergence applies. No one-sided support for \(v\) is assumed.

The model causal solution of \(\Lcal w_*=-C_0 V_{*,y}\) has density
\[
 z_*(s,\xi)=\int_0^s -C_0i(\xi-d(s-s'))v(s',\xi-d(s-s'))
 \exp\left(-\int_{s'}^s(\xi-d(s-\sigma))^2\dd\sigma\right)\dd s' .
\]
For finite \(s\) this is a bounded continuous density with uniformly bounded compact frequency support: the input profiles have finite frequency support for finite \(s\), and their convolution is continuous. In particular
\begin{equation}\label{zerofreq}
 z_*(s,0)=\frac{-C_0i}{d}\int_{-ds}^0 \zeta v(s+\zeta/d,\zeta)e^{\zeta^3/(3d)}\dd\zeta.
\end{equation}
Here \(C_0=2ir_0\Delta^2/(\kappa_a(r_0)\kappa_b(r_0))\ne0\). The integrand has one sign before its common nonzero complex coefficient. By continuity the integral is nonzero precisely if some \(s'\in(0,s)\) satisfies
\[
 \zeta=-d(s-s')<0,\qquad v(s',\zeta)>0 .
\]
A positive convolution at this frequency is equivalent to the existence of \(\xi_a>0,\xi_b<0\) with \(\xi_a+\xi_b=\zeta\) and both densities positive: positivity at such an interior point persists on an interval, and a positive integral requires such a point. Set \(t_a=s'-\xi_a/d_a\), \(t_b=s'+\xi_b/d_b\). Both \(t_i<s'<s\), their pulse values are positive, and the frequency relation is precisely
\[
 d_a(s'-t_a)-d_b(s'-t_b)=-d(s-s')
 \quad\Longleftrightarrow\quad d_a t_a-d_b t_b=ds .
\]
As \(d(s-t_a)=d_b(t_a-t_b)>0\), necessarily \(t_a>t_b\). Conversely, given positive pulse times \(t_a>t_b\) and \(s=(d_a t_a-d_b t_b)/d\), this identity gives \(s>t_a>t_b>1\). Choose any \(s'\in(t_a,s)\) and put \(\xi_a=d_a(s'-t_a)>0\), \(\xi_b=-d_b(s'-t_b)<0\). These sum to \(-d(s-s')\) and both densities are positive. Hence the convolution is positive, proving the iff at each fixed \(s\). Under \eqref{timing}, the continuous coefficient \(z_*(s,0)\) is nonzero and has a fixed phase on a small compact interval \(I\subset(1,S_0)\). Choose \(\chi_0\ge0\), smooth nonzero, supported in \(I\), so \(\int\chi_0 z_*(s,0)\dd s\ne0\).

Take \(\eta_0\) real even smooth, compact in \((-1,1)\), \(\eta_0(0)=1\); put \(R=\rho_0/\delta\ge1\) and \(\psi_R(s,y)=\chi_0(s)\eta_0(y/R)\). In the inverse transform convention above, Fubini and substitution \(\mu=R\xi\) give
\[
 \ip{w_*}{\psi_R}=\int\chi_0(s)z_*(s,\mu/R)\widehat{\eta_0}(-\mu)\dd\mu\dd s
 \longrightarrow 2\pi\int\chi_0(s)z_*(s,0)\dd s\ne0,
\]
using the ordinary unnormalized Fourier transform of \(\eta_0\), dominated convergence and smoothness of \(\eta_0\). No spatial integrability of \(w_*\) is assumed.

The backward terminal solution of \(\Lcal^*\phi_R=\psi_R\), \(\phi_R(S_0)=0\), is
\begin{align}
 \phi_R(s,y)&=\int_0^{S_0-s}e^{iA_o ty}\chi_0(s+t)b_R(t,y)\dd t,\notag\\
 b_R(t,y)&=e^{-A_o^2t^3/12}
     \int_{\R}G_t(z)e^{-iA_o tz/2}\eta_0((y-z)/R)\dd z,\quad
 G_t(z)=(4\pi t)^{-1/2}e^{-z^2/(4t)}.\label{kernel}
\end{align}
Indeed the kernel \(G_t(y-x)\exp(iA_ot(y+x)/2-A_o^2t^3/12)\) solves \((\partial_t-\partial_{yy}-iA_o y)K=0\) and has delta initial data, by differentiation. The resulting dual identity is
\begin{equation}\label{dualpair}
 \ip{-C_0V_{*,y}}{\phi_R}=\ip{w_*}{\psi_R}.
\end{equation}
It holds distributionally (for each fixed \(R\) the test is rapidly decreasing in \(y\), and one may truncate before integrating by parts). The models and actual fields vanish on \(0<s<1\), so insertion of a time cutoff equal to one for \(s\ge1/2\) and zero near zero is harmless.

We need an even broad test to avoid an absolute-value logarithm in the curvature pairing. For fixed \(j\) and \(k\le2\), \(0\le t\le S_0\), direct estimates of the kernel give for every fixed \(J\)
\[
 |\partial_t^k\partial_y^j b_R(t,y)|\le C_{J,j,k}(1+|y|/R)^{-J}.
\]
To justify derivatives at \(t=0\), use \(\partial_t^aG_t=\partial_z^{2a}G_t\) for \(t>0\) and integrate those derivatives onto the smooth cutoff, phase and polynomial \(z\)-factors from time derivatives. All resulting Gaussian moments are bounded uniformly on the finite time interval; \(R^{-j}\le1\), and the spatial weight follows from \(1+|y|/R\le(1+|y-z|/R)(1+|z|/R)\). The approximate identity yields the transferred limits at \(t=0\). This argument avoids a singular bound on \(\norm{\partial_tG_t}_1\).

Differentiating \eqref{kernel} in \(y\) up to three times leaves an oscillatory integral in \(t\) with the same derivative bounds (extra powers of \(t\) are harmless). The endpoint at \(S_0-s\) vanishes along with derivatives since \(\chi_0\) is supported away from \(S_0\). Integration by parts in \(t\) once gives
\[
 |\partial_y^j\phi_R|\le C_J\langle y\rangle^{-1}(1+|y|/R)^{-J},\qquad 0\le j\le3 .
\]
Twice for \(j=0\), using \(b_R(0,y)=\eta_0(y/R)\), gives
\begin{equation}\label{odd}
 \phi_R(s,y)=-\frac{\chi_0(s)\eta_0(y/R)}{iA_o y}
       +O_J(|y|^{-2}(1+|y|/R)^{-J})\qquad(|y|\ge1).
\end{equation}
Consequently \(\norm{\partial_y^j\phi_R}_2\le C\) and \(\norm{y\partial_y^j\phi_R}_2\le C\sqrt R\) for \(j\le3\) on \(0<s<S_0\).

\subsection{Testing the exact coupled response}
Let \(\zeta\) be a fixed real even smooth cutoff supported in \((-3\rho_0,3\rho_0)\), one on \([-2\rho_0,2\rho_0]\), and define \(\Psi=\zeta(\delta y)\phi_R\). It is a true collar test, inherits the norm bounds just proved, and the cutoff is one on the support of \(\psi_R\). The time cutoff described after \eqref{dualpair} is implicit.

In the pairings below, \(\Lcal^*\Psi=\psi_R+E_R\) with \(E_R=-2\partial_y\zeta(\delta y)\partial_y\phi_R-\partial_{yy}\zeta(\delta y)\phi_R\), and \(\norm{E_R}_{L^2_sH^1_y}\le C\delta\). The implicit time cutoff also produces a time-derivative term supported in \(0<s<1\), where the actual fields, force and models vanish; that term contributes zero to all the pairings below. The cutoff derivative notation here means the derivative of the composite. Since \(\norm{\psi_R}_2\le C\sqrt R\) and \(\norm{\partial_y\psi_R}_2\le CR^{-1/2}\), \eqref{weakw} gives
\[
 |\ip{w_\delta}{\Lcal^*\Psi}|
 \le CM_\delta(R^{-1/2}+\delta\sqrt R+\delta)\le C\sqrt\delta M_\delta .
\]
The diffusion term in \eqref{scaled} pairs \(w_\delta\) against \(h=\partial_{yy}((m^2-1)\Psi)\). The exact linear identity for \(m^2-1\) and the weighted derivative bounds up to order three give \(\norm h_2+\norm{h_y}_2\le C\delta(1+\sqrt R)\). Similarly the first-order term has \(h=-\delta\partial_y(a\Psi)\) with \(H_y^1 L_s^2\) norm \(O(\delta)\), and the zeroth-order term \(O(\delta^2)\). By \eqref{weakw} their pairings are \(O(\sqrt\delta M_\delta)\).

\paragraph{Curvature term.}
In \(\ip{i\ell c_1 K_\delta}{\Psi}\), the part on \(|y|\le1\) and the remainder of \eqref{odd} cost \(C\norm{K_\delta(s)}_\infty\) at each \(s\). For the leading \(1/y\) term on \(|y|\ge1\), both radial test cutoffs are even, so the constant \(c_1(r_0)K_\delta(s,0)\) integrates to zero on the symmetric collar by oddness. By \eqref{Ktrace} and smooth coefficients the remaining difference is bounded by
\[
 C\delta\sqrt{|y|}\norm{p_\delta(s)}_2+
 C\delta|y|\norm{K_\delta(s)}_\infty .
\]
Integrating against \(1/|y|\) on \(1\le|y|\le R\) gives
\(C\delta\sqrt R\norm{p_\delta(s)}_2+C\delta R\norm{K_\delta(s)}_\infty\). Cauchy in \(s\), the \(L^2_sL^\infty\) bound, and \(\delta R=\rho_0\) now give
\begin{equation}\label{curvature}
 |\ip{i\ell c_1K_\delta}{\Psi}|\le C\sqrt\delta M_\delta .
\end{equation}
Without the odd cancellation, simply integrating the absolute value of the leading tail would lose a logarithm.

\paragraph{Viscous coupling.}
The scaled pairing of the last term of \eqref{scaled} converts to the physical test \(m e^{-i\omega\tau}\Psi(s,y(r))\) with \(\dd\tau\dd r\). Its support is inside \(Q_{\rm rad}\); its \(L^2\) norm is bounded and its radial derivative is \(O(\delta^{-1})\) in \(L^2\), by the scaled Jacobian and derivative bounds. Integrate \(T\Omega\) once in \(r\), using the actual smooth collar coefficients. This yields
\[
 |\ip{\delta^2\nu e^{i\omega\tau}T\Omega}{\Psi}|
 \le C\delta^2\nu\delta^{-1}\norm{D_k\Omega}_{L^2(Q_{\rm rad})}
 \le C\delta^2\delta^3\delta^{-1}\delta^{-7/2}M_\delta
 =C\sqrt\delta M_\delta.
\]
In particular no second derivative of \(\Omega\) or bound outside \(J_{\rm rad}\) is required.

\paragraph{The actual force.}
By \eqref{product} and \eqref{coeff}, the true first force differs from the approximate-product first force by \(h_1'+h_2\) of rough norm \(O(\delta^{-1/2})\). Pairing its scaled contribution against the same physical test costs \(O(\delta^2(\delta^{-1}+1)\delta^{-1/2})=O(\sqrt\delta)\). The approximate scaled force is exactly
\[
 G_{\rm app}=mC(r)\eta(r)V_{*,y}+
  \delta((C\eta)' + B\eta)V_*.
\]
The leading coefficient equals \(C_0\) at \(r_0\) and differs by at most \(C\delta|y|\) throughout the fixed collar. For \(0<s<S_0\), \(yV_{*,y}\) and \(V_*\) have bounded \(L^2\) norms by \eqref{profile}; hence the difference paired with \(\Psi\) is \(O(\delta)\). Removing the radial cutoff costs \(O(\delta^3)\), since \(|V_{*,y}|\le C\langle y\rangle^{-3}\), \(|\phi_R|\le C\langle y\rangle^{-1}\) off \(|y|>2\rho_0/\delta\). Thus
\[
 |\ip{G_\delta}{\Psi}-\ip{C_0 V_{*,y}}{\phi_R}|\le C\sqrt\delta.
\]
By \eqref{dualpair} and the limiting broad pairing, the second pairing is bounded below in modulus by a fixed positive constant. Testing \eqref{scaled} with \(\Psi\) and using all preceding graph bounds yields
\(c_0\le C\sqrt\delta M_\delta+C\sqrt\delta\).
For small \(\delta\), \(M_\delta\ge c\delta^{-1/2}\), proving the finite-time reduced lower bound \(\delta^{-5/2}=\nu^{-5/6}\) using only the graph norm on \(Q_{\rm rad}\). Shrinking the fixed collar does not change the broad pairing limit, since \(R=\rho_0/\delta\to\infty\). This proves Theorem~\ref{opposite}, with the independently established global weighted upper bound. The actual test never assumes localization of the unknown poloidal potential or a uniform bound on its vorticity. Failure of the timing condition throughout the horizon removes only the leading-model zero-frequency witness; no improved bound or stability conclusion for the actual response follows.

\section{The old graph loss and comparison with prior work}
\begin{proof}[Proof of Proposition~\ref{old}]
For \(a=(1,L),b=(2,L)\) we have \(\Delta=L\) and \(\kappa_b^2-\kappa_a^2=3\). The projection of the true force on \(E_o\) is \(\kappa_o\chi\); its coefficient of \(u_a u_b\) is smooth and bounded away from zero on a smaller fixed collar of \(r_0\), by \eqref{coeff}. This projection annihilates every scalar-pressure gradient exactly because \((\ell_or,-n_o)\cdot(n_o/r,\ell_o)=0\). For the common nonnegative time envelope, the two profile functions in \eqref{Ai} coincide, since \(A_a=A_b\). They are strictly positive at \(y=0\) on a time interval inside the drive; hence the approximate product has \(L^2_{\tau,r}\) norm at least \(c\delta^{-1}\) on a fixed positive scaled-measure subset of the collar. The exact product error \eqref{product} is \(O(\delta^{-1/2})\), smaller. For these fixed labels on the collar, \(\Y\) dominates the \(L^2(\dd r)\) norm of each velocity-force component (the nonzero axial derivative controls the third), and so dominates this pressure-free projection. This proves the raw lower bound.

For the original graph, the corrector \(W_{p,c}\) was shown to have bracket at least \(c\delta^{-3}\). The remainder from Theorem~\ref{same} has \((\nu L_o)^{1/4}[W_{p,o}-W_{p,c}]\le C\delta^{-2}\), hence its vorticity bracket is \(O(\delta^{-11/4})\), which is lower order. Therefore the actual original graph term \((\nu L_o)^{1/4}[W_{p,o}]\ge c\delta^{-9/4}=c\nu^{-3/4}\). This recovers the original graph obstruction for the chosen drives without treating raw-force failure as automatic response failure.
\end{proof}

\paragraph{Relation to resonant packet methods.}
The recent preprint of Li \cite{Li}, Section 6.1 (especially Eq.\ (6.1), Lemma 6.1 and Proposition 6.3) and Section 6.3 (Eqs.\ (6.9)--(6.10), Lemma 6.6), constructs resonant second-order fields for actual homogeneous packets, including two toroidal inputs and their coupled poloidal response. Part H, Proposition 5(iv), and Part D, Proposition 2(a), supply further technical estimates, including the possibility of a nonlocal \(T_D^{-1}\) potential. Recognition of a resonant TT field, use of an Airy or phase-integral correction, and isolation of a poloidal response are not first introduced here. In Chen--Masmoudi--Wei--Zhang \cite[\S6.3, Remark 13.13]{CMWZ}, stationary multiplier and stationary axisymmetric source examples already show genuine graph obstructions; their Lemmas 11.12--11.13 use one-sided transport and smoothing of low-order moments to obtain a compact double primitive. The present same-sign construction applies this type of idea to exact time-dependent prescribed TT drives on the physical disk. The sharper opposite-sign result uses a broad adjoint pairing in the actual coupled problem, and does not follow merely from a failed localized scalar ansatz.

In Li \cite[Proposition 4.1, pp.\ 15--16]{Li}, the homogeneous initial-data packet obeys a (P1) amplitude bound, which for fixed labels and fixed initial \(H^2\) size is \(O(1)\). The histories here are prescribed shear-driven responses with \(O(1)\) conditional poloidal and strong-drive graphs, not those homogeneous packets. Indeed the same compact scaling that gives the raw lower bound yields a \(c\delta^{-1/2}\) lower bound on the supremum of an actual scalar in the resonant collar/time interval: the approximant has such size on a scaled set of positive measure while \eqref{error} is \(O(1)\), so an actual uniformly \(O(1)\) pointwise field is impossible. Consequently these histories do not satisfy the fixed-label homogeneous amplitude hypothesis with an \(O(1)\) seed-size parameter, and our results are neither a contradiction to Li's homogeneous packet bounds nor a verification or refutation of its nonlinear theorem. The cited sections contain relevant resonance constructions but have not been established to imply the exact two-sign prescribed-family comparison above. We make no claim of exhaustive priority.

The fixed common-pitch autonomous stability problem is different: the ratio \(n/\ell\) is identical on a fixed helical lattice, so \(\Delta=0\) for two nonzero modes there, while the explicit lower-bound cases here have \(\Delta\ne0\). Our prescribed time-varying potentials need not arise through the autonomous evolution of initial perturbations, and the forcing used for the output is only the specified TT contribution, not the full nonlinear source. Similarly, a bound for homogeneous linear TT histories on an interior annulus does not exclude these driven examples: the input source itself is different. The separate bounded-pitch isolated scalar response estimates do not imply these coupled bounds, since the poloidal derivative force remains present. No general \(\nu^{2/3}\) nonlinear stability theorem or counterexample is inferred, and no conclusion about uniform mode summation, mean outputs or wall/axis resonances is sought. The sharp opposite-sign exponent here is for the specified unequal-label family with the pulse-timing witness and reduced integrated norm only. The criterion classifies the leading-model zero-frequency witness, not all possible mechanisms in the actual output.

\section*{AI disclosure and license}
AI tools were used for mathematical development, drafting, literature
comparison and review of fixed manuscripts. OpenAI Codex assisted with
preparation and checking of this submission. The text was primarily
AI-generated. The author reports that the contribution has not yet been
personally checked and understood. AI-assisted reviews and finite checks
are not human peer review or full Lean formalization.
This article and its accompanying scholarly material are distributed under
\href{https://creativecommons.org/licenses/by-sa/4.0/}{CC BY-SA 4.0}.
\end{document}